\documentclass[11pt,letterpaper]{article}
\usepackage[margin=0.94in,top=0.92in,bottom=0.92in,headheight=16pt]{geometry}
\usepackage{amsmath,amssymb,booktabs,xcolor,fancyhdr}
\definecolor{ink}{HTML}{132D41}
\definecolor{teal}{HTML}{00655F}
\definecolor{muted}{HTML}{4B6070}
\definecolor{wash}{HTML}{E8F5F3}
\usepackage[colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal,pdfauthor={Manny Villegas},pdftitle={Sharp entanglement bounds from partial Gaussian covariances and global purity}]{hyperref}
\newcommand{\hd}[1]{\par\medskip{\color{teal}\sffamily\bfseries #1}\par\nobreak}
\newcommand{\pagehead}[2]{{\color{teal}\sffamily\small\bfseries #1}\par{\color{ink}\sffamily\LARGE\bfseries #2\par}\smallskip}
\newcommand{\EN}{E_{\mathrm N}}
\newcommand{\CW}{C_{\mathrm W}}
\newcommand{\pt}{\widetilde{\nu}}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\pos}[1]{\left[#1\right]_+}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\atanh}{\operatorname{arctanh}}
\newcommand{\bmat}[1]{\begin{pmatrix}#1\end{pmatrix}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\panel}[1]{\par\smallskip\begingroup\setlength{\fboxsep}{10pt}\noindent\colorbox{wash}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{\color{ink}#1}}\par\endgroup\smallskip}
\begin{document}
\color{ink}
{\sffamily\bfseries\fontsize{20.74}{25}\selectfont Sharp entanglement bounds from partial\\Gaussian covariances and global purity\par}
\smallskip
{\sffamily\large Manny Villegas}\quad{\sffamily\small Independent researcher\quad / \quad 31 December 2026}\par
\medskip
{\small\textbf{Abstract.} Which entangled Gaussian states can be distinguished from separable states using only part of the covariance matrix? We fix one commuting quadrature per mode and a lower bound on global purity. For any finite bipartition, the minimum logarithmic negativity equals the positive part of the Gaussian Wyner common information of the measured outcomes minus the allowed global R\'enyi-2 entropy. We construct a state attaining the minimum at the specified purity and a separable optimizer whenever the minimum vanishes. For two modes we also solve the problem with only one momentum unmeasured. In an example, two more variance measurements lower the maximum compatible separable purity from 0.21342 to 0.16352. For several modes we give the maximum separable purity when all quadratures of one party and all positions of the other are specified.\par}
\hd{1 \quad What the measurements determine}
There are $a,b\ge1$ modes on the two sides, $n=a+b$ and $m=\min(a,b)$. Use local canonical coordinates so the measured quadratures are positions. Order the positions first and the momenta second, with Alice before Bob in each. Write $V$ for twice the symmetrized covariance with $[q_j,p_k]=i\delta_{jk}$. The vacuum has $V=I$. A physical covariance satisfies $V+i\Omega\succeq0$. Means can be arbitrary. The measured block and the whitened cross-covariance are
\[
 Q=\bmat{Q_A&X\\X\tr&Q_B}>0,\qquad R=Q_A^{-1/2}XQ_B^{-1/2}.
\]
Let $r_1\ge\cdots\ge r_m\ge0$ be the singular values of $R$. They are below one by the Schur complement. Put $s_i=\atanh r_i$ and $c=\sum_i s_i$. All logarithms are natural. For Gaussian outcomes $c=\CW(q_A;q_B)$ \cite[Thm.~2.2(d), Eq.~(33)]{wyner}. This is the infimum of $I(q_A,q_B;Z)$ over classical variables $Z$ that make the two outcome vectors conditionally independent. 

\panel{\textbf{Theorem 1.} Suppose $Q>0$ is fixed and the global Gaussian purity is at least $\mu_0\in(0,1]$. With $[x]_+=\max(x,0)$,
\[
 \min_{V:\,V_{qq}=Q,\ \mu(V)\ge\mu_0}\EN(V)
   =\pos{\sum_{i=1}^m\atanh r_i+\log\mu_0}.
\]
The same minimum holds at exact purity $\mu_0$. A separable Gaussian completion exists precisely when $\mu_0\le e^{-c}$.}

\hd{Measurement assumptions}
The purity bound is external information about the same preparation at the measurement plane. We impose no energy bound. Repeated joint homodyne shots in one setting give access to $Q$. With one mode per party, variances of $q_A,q_B,q_A+q_B$ determine $Q$ by polarization.

For two modes $r_1=|\rho|$ is the absolute Pearson correlation. The data force entanglement precisely when $|\rho|>(1-\mu_0^2)/(1+\mu_0^2)$. At $\mu_0=1/2$ the cutoff is $0.6$. Without a purity guarantee every positive definite $Q$ admits a separable Gaussian completion.

{\small\color{muted}\textbf{MSC 2020}\quad 81P40 \qquad\textbf{Keywords}\quad Gaussian states, logarithmic negativity, covariance completion\par}
\newpage
\pagehead{2 \quad / \quad THEOREM 1}{A lower bound for every completion}
Write $\Omega=\bmat{0&I\\-I&0}$ and $T=\diag(I_a,-I_b)$. Partial transposition reverses Bob's momenta \cite{simon}. Let $\pt_1\ge\ldots\ge\pt_n>0$ be the symplectic eigenvalues of the transposed covariance, including multiplicities. For Gaussian states, in our units \cite[Eq.~(57)]{vidal} (see also \cite{lami}),
\[
 \mu=(\det V)^{-1/2},\qquad \prod_j\pt_j=1/\mu,\qquad
 \EN(V)=\sum_j[-\log\pt_j]_+=\sum_j[\log\pt_j]_++\log\mu.
\]
Here $\EN=\log\|\rho_{AB}^{\,\mathrm{T}_B}\|_1$ and $-\log\mu$ is the global R\'enyi-2 entropy. The last equality isolates the contribution of the large symplectic eigenvalues.

\hd{A product inequality}
We show that for $1\le k\le m$,
\begin{equation}
 \prod_{j=1}^k\pt_j\ \ge\ \exp\!\left(\sum_{j=1}^k s_j\right).
 \tag{1}
\end{equation}
Use local coordinate changes $q\mapsto Gq$, $p\mapsto G^{-\mathsf T}p$ with $G$ block diagonal by party. Whitening followed by a singular value decomposition makes $Q$ a direct sum, up to ordering, of pairs $Q_i=\bmat{1&r_i\\r_i&1}$ and unpaired ones. The changes are local symplectic and preserve both purity and logarithmic negativity.

Set $V=\bmat{Q&F\\F\tr&P}$ and $S=P-F\tr Q^{-1}F$. Taking the Schur complement of $Q$ in $V+i\Omega\succeq0$ and testing on real vectors yields $S\succeq Q^{-1}$. No symmetry or vanishing of $F$ is assumed. Factor $V=LL\tr$ and define
\[
 L=\bmat{Q^{1/2}&0\\F\tr Q^{-1/2}&S^{1/2}},\quad
 W=L\tr\bmat{0&T\\-T&0}L=\bmat{K&B\\-B\tr&0},\quad B=Q^{1/2}TS^{1/2}.
\]
The real skew matrix $W$ has singular values $\pt_1,\pt_1,\ldots,\pt_n,\pt_n$. Indeed, with $D=\diag(I,T)$, $W=(DL)\tr\Omega(DL)$ is similar to $\Omega DVD$. Skew symmetry then gives the pairing.

If $\sigma_j$ are the descending singular values of $B$, compress $W$ onto the first $k$ left singular vectors in the top half and the corresponding right vectors in the bottom half. The compression is $\bmat{K'&\Sigma\\-\Sigma&0}$, $\Sigma=\diag(\sigma_1,\ldots,\sigma_k)$. Swapping its block columns gives absolute determinant $\prod_{j\le k}\sigma_j^2$ regardless of $K'$. Left and right multiplication by contractions cannot increase any ordered singular value, by the best rank approximation formula. Thus the determinant is at most $\prod_{j\le k}\pt_j^2$.

Finally $BB\tr\succeq Q^{1/2}TQ^{-1}TQ^{1/2}$. On each pair $T$ swaps the sum and difference directions, giving eigenvalues $e^{2s_i},e^{-2s_i}$ on the right. The rest are ones. Eigenvalue monotonicity gives $\sigma_j\ge e^{s_j}$ for $j\le m$. This proves (1). Taking $k=m$ gives $\sum_j[\log\pt_j]_+\ge c$ and hence the claimed lower bound.

\newpage
\pagehead{3 \quad / \quad THEOREM 1}{Attaining the bound at every purity}
\hd{An explicit state for every input}
Work in the local coordinates of the proof. Put $h=-\log\mu_0\ge0$. If $c>0$, set $t_i=hs_i/c$. If $c=0$, take $t_i=h/m$. Thus $\sum_i t_i=h$. Give each position pair $Q_i$ zero position--momentum cross-covariance and take its momentum variances in the normalized sum and difference directions to be
\[
 P_{i,+}=\frac{e^{2t_i}}{1+r_i},\qquad P_{i,-}=\frac{1}{1-r_i}.
\]
Use independent pairs and leave unpaired modes in vacuum. The ordinary symplectic eigenvalues of pair $i$ are $e^{t_i}$ and $1$. This proves physicality and gives total purity $e^{-h}$. Transposing Bob's momentum exchanges the two momentum directions, giving the pair of transposed symplectic eigenvalues
\[
 e^{s_i},\qquad e^{t_i-s_i}.
\]
Consequently the logarithmic negativity is $\sum_i[s_i-t_i]_+$. If $h\le c$ all $t_i\le s_i$, while if $h\ge c$ all $t_i\ge s_i$. The sum is exactly $[c-h]_+$. Inverting the local coordinate changes recovers the specified $Q$.

\hd{A separable completion whenever the floor is zero}
For $t_i\ge s_i$, the position block dominates $(1-r_i)I_2$ and the momentum block dominates $(1-r_i)^{-1}I_2$. Their block diagonal lower bound is the covariance of two independent squeezed vacua. Add the positive residual by correlated classical Gaussian displacements, using half the residual as their physical covariance. This realizes a mixture of product states. Taking the product over pairs and undoing the local transforms preserves separability. The converse follows because any separable state has zero logarithmic negativity. This argument avoids assuming that every multimode state with positive partial transpose is separable \cite{ww}. \hfill$\square$

\hd{Only some modes measured}
If at least one mode of each party is measured, the same formula holds with the observed submatrix and the purity of the full state. Indeed, selecting coordinates on each side compresses $R$ to $U_A R U_B\tr$. For a full row rank selection $H_A$,
\[
 U_A=(H_AQ_AH_A\tr)^{-1/2}H_AQ_A^{1/2},\qquad U_AU_A\tr=I,
\]
and similarly for Bob. Ordered singular values cannot increase. This gives the lower bound from the observed data. Conversely, complete the observed modes as above and append independent vacuum modes. No reduction of the purity to a marginal purity is used.

\panel{\textbf{Pooling can matter.} Two position pairs with $r_1=r_2=0.6$ and global purity $0.4$ give a joint floor $\log(1.6)\approx0.470$ nats. Either observed pair alone permits zero at that same global purity. No separate purity value was supplied for either pair.}

\newpage
\pagehead{4 \quad / \quad TWO MODES}{One unmeasured momentum}
We now fix the covariance $K$ on $(q_A,p_A,q_B)$ and reuse $m,h$ as local scalar parameters. The observations on $A$ may require distinct settings. Only the row and column of $p_B$ remain unknown. Write
\[
 K=\bmat{A&c\\c\tr&d}>0,\quad M=A-cc\tr/d,\quad m=\det M,\quad
 h=\det A-m\ge0,\quad v=\mu^{-2}.
\]
\panel{\textbf{Theorem 2.} A Gaussian completion exists exactly when $1\le m\le v$. Put
\[
 z=(m-1)(v/m-1),\qquad T=m+v/m+\pos{2\sqrt h-\sqrt z}^{\,2}.
\]
The least logarithmic negativity in nats for either exact purity $\mu$ or the same purity floor is
\[
 \boxed{\quad\min\EN=\tfrac12\pos{\log\frac{T+\sqrt{T^2-4v}}{2v}}\quad}.
\]
A separable completion exists at this purity exactly when $z\ge h$.}
\hd{Proof and an attaining completion}
A squeeze sets $d=1$. A local determinant-one map whitens $M$ to $wI$, $w=\sqrt m$, then rotates the transformed $c$ to $(k,0)\tr$, $k=\sqrt{h/w}$. In order $(q_A,q_B,p_A,p_B)$ write
\[
 V=\bmat{Q&F\\ F\tr&P},\quad Q=\bmat{w+k^2&k\\k&1},\quad
 S=P-F\tr Q^{-1}F=\bmat{w&b\\ b&b^2/w+v/m}.
\]
Indeed $F$ has first column zero and $P_{11}=w$. Also $\det Q=w$ and $\det V=v$.

Take $J=I$ for ordinary uncertainty and $J=\diag(1,-1)$ for partial transpose. The test at scale $t\ge0$ adds $itJ$ to the upper right block and its adjoint below. By Williamson reduction the largest feasible $t$ is the smallest corresponding symplectic eigenvalue \cite{weedbrook}. The real part of the Schur complement gives $S\succeq t^2JQ^{-1}J$. Replacing $(F,P)$ by $(0,S)$ keeps $K,v$ fixed and makes this necessary test sufficient for both choices of $J$. The smaller of the two partial-transpose symplectic eigenvalues cannot decrease. Their fixed product $\sqrt v\ge1$ implies that $\EN$ can only decrease or stay constant \cite{vidal}.

For the replacement at $t=1$, physicality is $w\ge1$, $v\ge m$ and $|b/w+k|\le r$, where
$r^2=(w-1/w)(v/m-1)$. Indeed $\det(S-Q^{-1})=r^2-(b/w+k)^2$. If $w=1$, the first diagonal difference vanishes, forcing $b=-k$ and leaving $v\ge1$.

For $F=0$ the squared partial-transpose eigenvalues are those of $QJSJ$. Their product is $v$ and their sum is $m+v/m+w(b/w-k)^2$. Since a smaller sum at fixed product increases the smaller root, take $b/w=\min(k,-k+r)$, giving $T$. Undo the local changes. The positive-partial-transpose test reflects the interval through zero, so the two intervals meet iff $r\ge k$, or $z\ge h$. This suffices for two-mode separability \cite{simon}. For a purity floor, add classical noise to $p_B$ alone until equality. This increases the determinant continuously, preserves $K$ and preserves every feasible partial-transpose scale. \hfill$\square$

\newpage
\pagehead{5 \quad / \quad FIVE VARIANCES}{When two more readings force entanglement}
Use $X=q_A+p_A$, $Z=q_A-p_A$ and $Y=q_B$. The two pure states in \cite[Sec.~09]{flow} give identical variances. An independent purity floor gives these sharp conclusions.
\begin{center}
\begin{tabular}{lcc}
\toprule
 & Three readings & All five readings\\
\midrule
Measured variances & $X,Y,X+Y$ & also $Z,Z+Y$\\
Maximum separable purity & $0.2134217653$ & $0.1635160396$\\
Least $\EN$ at $\mu\ge0.20$ & $0$ & $0.0971615963$\\
Least $\EN$ at $\mu\ge0.50$ & $0.8513377719$ & $0.8573841834$\\
\bottomrule
\end{tabular}
\end{center}
\panel{\textbf{Decision.} Throughout $0.16351603958659\le\mu_0\le\sqrt6-\sqrt5$, the five readings with purity floor $\mu_0$ force entanglement. The three readings with that same floor admit a separable Gaussian state. At the exact five-reading threshold a separable optimizer exists.}

\hd{Reducing the unresolved measurement to one scalar}
In the order $(X,Z,Y,X+Y,Z+Y)$ the variances are $(30,2,1,41,5)$. Polarization gives doubled covariances $5,1$ with $Y$. Let $g$ be the missing doubled symmetrized covariance of $X,Z$. Inverting the change of coordinates gives
\[
 K(g)=\bmat{8+g/2&7&3\\7&8-g/2&2\\3&2&1},\quad
 m=\frac{5-(g-5)^2}{4},\quad h=20-\frac52g .
\]
For example $M$ has diagonal entries $g/2-1$ and $4-g/2$, with off-diagonal entry $1$. The physical domain is $4\le g\le6$, further restricted by $m\le v$ if a purity is given. At purity one only $g=4,6$ remain. Under a fixed nonzero interaction proportional to $q_Aq_B$ these examples have opposite local entropy rates \cite{flow}.

\hd{A sharp separability cutoff}
Solving $z\ge h$ yields $\mu^2\le p(g)=(m-1)/[m(m+h-1)]$. The maximum of $p$ is attained in the interior. The derivative vanishes there precisely at the unique root in $(4,6)$ of
\[
 g^5-20g^4+148g^3-460g^2+256g+1120=0.
\]
Sturm counting gives one root, $g_*\simeq5.213854468704$. Exact rational tests give
$0.16351603958658<\sqrt{p(g_*)}<0.16351603958659$. The three-reading comparison uses $\pos{\atanh(5/\sqrt{30})+\log\mu}$ by Theorem~1, since $X,p_A$ form a canonical pair.

\hd{Positive minima}
For $v=4,25$ the full interval is feasible and $z<h$. Then $T=1+v+4(h-\sqrt{hz})$. Here $z$ is strictly concave in $g$ since $(m-1)(v/m-1)$ is increasing and strictly concave in $m$ on $[1,5/4]$. The geometric mean is concave and increasing in each positive input. Hence $T$ is strictly convex inside and the endpoint slopes point inward. Solve $(hz)'=2h'\sqrt{hz}$, retaining the negative sign after squaring. The minimizing $g$ is $5.796983073681$ at $v=4$ and $5.308118014994$ at $v=25$. The table reports rounded values.

\newpage
\pagehead{6 \quad / \quad SEVERAL MODES}{Maximum purity of a separable completion}
Let $K>0$ now specify all quadratures of $n$ modes on Alice's side and the $b$ positions on Bob's side, with block form $\left(\begin{smallmatrix}A&C\\C\tr&D\end{smallmatrix}\right)$. Append Bob's $b$ momenta. This section concerns separability itself, even for cuts where positive partial transpose alone is inconclusive.

\panel{\textbf{Theorem 3.} Set $Z=A+i\Omega_A$. Require $Z\succeq0$, $\operatorname{ran} C\subseteq\operatorname{ran} Z$ over $\mathbb C$, and $H=D-C\tr Z^{+}C>0$, where $+$ denotes the Moore--Penrose inverse. These three conditions are necessary and sufficient for a finite separable Gaussian completion. Write $H=R+iJ$ with real $R,J$, and $L=R^{-1/2}JR^{-1/2}$. Then
\[
 B_* = R^{1/2}(I-\sqrt{L\tr L})R^{1/2},\quad
 \boxed{\ \mu_{\rm sep,max}^2=\frac{\det B_*}{\det K}\ },\quad
 V_*=\diag(K,B_*^{-1}).
\]}
\hd{Proof}
By the Gaussian separability criterion \cite[Prop.~1]{ww}, a separable $V$ dominates some product covariance $\gamma_A\oplus\gamma_B$. Let $B>0$ be the position block of $\gamma_B$. Restriction gives $K\succeq\gamma_A\oplus B$, hence
\[
 \bmat{Z&C\\ C\tr&D-B}\succeq0 .
\]
The generalized Schur complement gives exactly the range and positivity conditions on $Z$ and $B\preceq H$. In particular a null vector of $H$ rules out every positive $B$.

Write $V/K$ for the Schur complement of $K$ in $V$. For each fixed vector of omitted momenta, minimize the quadratic form of $V$ over the measured coordinates. Domination by the product gives $V/K\succeq\gamma_B/B\succeq B^{-1}$. The last inequality is the real part of ordinary uncertainty. Thus $\det V\ge\det K/\det B$. Conversely any real $0<B\preceq H$ makes the displayed block positive. Taking its Schur complement from the bottom, including the range condition when $D-B$ is singular, gives a physical $\gamma_A=A-C(D-B)^+C\tr$. Then $\diag(K,B^{-1})$ dominates $\gamma_A\oplus\diag(B,B^{-1})$ and attains the determinant bound.

To maximize $\det B$, whiten by $R$ and put $L$ in orthogonal block form, writing $B'$ for $R^{-1/2}BR^{-1/2}$ in that basis. The determinant changes by a fixed factor. Each nonzero block has entries $\pm\sigma$ off the diagonal with $0<\sigma<1$. Test $B'\preceq I+iL$ in these coordinates against the unit vector $(1,\pm i)/\sqrt{2}$ giving the smaller eigenvalue. The mean of the two corresponding diagonal entries of real $B'$ is at most $1-\sigma$. Their product is at most $(1-\sigma)^2$. Each remaining kernel coordinate has diagonal at most one, including odd dimensions. Hadamard's inequality gives the bound, attained by $I-\sqrt{L\tr L}$, including repeated singular values. \hfill$\square$

\hd{Reduction to two modes}
For one mode each, use $m,h,d$ from Section~4. When $\det A>1$, direct inversion gives $H=d(m-1)/(\det A-1)$ and $\det K=dm$. If $m=1$ and $c\ne0$ no finite separable completion exists. If $c=0$, the maximum is $1/\sqrt{\det A}$, including vacuum. Adding positive momentum noise to a separable optimizer preserves separability and realizes every smaller positive purity.

\newpage
\pagehead{7 \quad / \quad STATISTICAL USE}{A finite-sample lower bound for two modes}
For $X=q_1+p_1$, $Y=q_2$, the doubled variances $V(X)=30$, $V(Y)=1$ and $V(X+Y)=41$ from Section~5 give $Q_{XY}=5$. Use $p_1$ as the conjugate of $X$. The correlation is $\rho=5/\sqrt{30}$. The exact separability threshold for these three readings is
\[
 \mu_{\rm crit}=\sqrt{(1-\rho)/(1+\rho)}=\sqrt6-\sqrt5\approx0.213422.
\]
An independent purity guarantee $\mu\ge0.5$ gives a floor of approximately $0.851338$ nats of logarithmic negativity. At purity one the floor is approximately $1.544485$ nats. In this section $V(U)$ denotes the doubled variance of $U$. We use only the commuting pair. The five-variance calculation in Section~5 assumes exact population moments.

\hd{Concordance of independent pairs}
Suppose independent, identically prepared Gaussian copies give continuous readings $(X,Y)$ without postselection. Fix the sign orientation in advance. Form $m'$ disjoint pairs of shots and count $K$ pairs for which the two differences have the same sign. Differencing removes unknown means. The standardized differences are correlated normal variables, so
\[
 K\sim{\rm Binomial}(m',p),\qquad p=\tfrac12+\arcsin(\rho)/\pi.
\]
Indeed the two signs are projections of an isotropic normal onto directions at angle $\arccos\rho$. The fraction of angles with different signs is $\arccos(\rho)/\pi$.

For $K>0$ let $p_L$ be the $\alpha$ quantile of $\mathrm{Beta}(K,m'-K+1)$, and take $p_L=0$ for $K=0$. This inverts the upper binomial tail \cite{cp}. With coverage at least $1-\alpha$ and a deterministic purity guarantee, a lower confidence bound on $\EN$ is
\[
 \left[\log\tan\!\left(\frac{\pi}{2}\max\{p_L,1/2\}\right)+\log\mu_0\right]_+ .
\]
For a negative orientation reverse one sign before collecting data. If orientation is chosen from the data use simultaneous two-sided limits. If purity is itself estimated with failure probability $\beta$, a union bound gives coverage at least $1-\alpha-\beta$.

\hd{Design calculation for the example}
At $\mu_0=0.5$ separability requires $p\le(2/\pi)\arctan 2$. The table uses $\alpha=0.05$ and exact binomial tails. Power assumes the example's population correlation. All values are design probabilities.

\begin{center}\small
\begin{tabular}{rrrrr}
\toprule
Shots & Disjoint pairs & Minimum concordances & Worst null rejection & Power\\
\midrule
50&25&22&3.71\%&56.48\%\\
100&50&41&4.69\%&87.58\%\\
200&100&79&3.63\%&98.79\%\\
400&200&152&4.92\%&99.9983\%\\
\bottomrule
\end{tabular}
\end{center}

\newpage
\pagehead{8 \quad / \quad SCOPE AND VERIFICATION}{What depends on the Gaussian assumption}
\hd{A separable counterexample outside the model}
Fix any $Q>0$ and any $\mu_0<1$. Start with independent squeezed vacua having position block $\epsilon I$ for $0<\epsilon<\lambda_{\min}(Q)$. With probability $1-\delta$ leave this product state alone. With probability $\delta$ apply classical local position displacements of joint mean zero and covariance $(Q-\epsilon I)/(2\delta)$. The separable mixture has exactly the prescribed doubled position covariance. Its purity is at least $(1-\delta)^2$, by positivity of the overlap of density operators. Choosing $\delta$ small enough exceeds $\mu_0$. Thus the second moments and a subunit purity floor cannot certify entanglement in this unrestricted model. This construction need not reproduce the full outcome distribution.

\hd{Relation to earlier work}
Estimating entanglement from incomplete measurements is an established problem \cite{anders,puentes}. The question here arose from a position-measurement argument for pure wave functions \cite[Sec.~12.5]{openai} and the example of unresolved entropy flow in \cite{flow}. The present results use finite covariance matrices alone. They are independent of the dynamical claims in those works.

For real Gaussian amplitudes, canonical correlations appear in the Schmidt construction of Bogdanov et al.\ \cite[Eqs.~(16)--(17)]{bog}. The classical correlation sum in Theorem~1 is known \cite{wyner}. Our optimization allows arbitrary unmeasured position--momentum correlations and fixes a bound on the global purity. The marginal purities can vary. This differs from the constraints on marginal and global purities in \cite{adesso,extremal} and from measurement protocols designed to reconstruct sufficient information for exact quantification \cite{haruna}. Theorem~3 uses the product covariance criterion \cite{ww} to optimize over unobserved momenta.

\hd{Reproducing the calculations}
In the supplied \texttt{anc/} directory run \texttt{python -B verify.py} and \texttt{python -B verify\_partial.py}. The reported runs used Python 3.12.10, NumPy 2.5.1, SciPy 1.18.1 and SymPy 1.13.1. The scripts require no network or external data.

The first script checks 640 synthetic states and 3,200 attaining completions across eight bipartitions. The second checks 500 two-mode states, 240 separable constructions and the polynomial root counts in Section~5. Direct spectra check the negativity formulas. Floating-point tests on well-conditioned matrices support the calculation. The proofs above establish the general claims.

\hd{Methodology and AI disclosure}
OpenAI Codex developed the arguments, searched the literature, drafted and revised the text, and wrote and ran the numerical and symbolic checks. Gemini 4 Neon High supplied an alternative argument for the two-mode separability threshold. DeepSeek V4.1 Flash 1214 was used for critical review of the mathematics. The text is primarily AI-generated. The results have not been formally verified or externally peer reviewed.

\newpage
\pagehead{9 \quad / \quad REFERENCES}{Sources}
\begingroup
\renewcommand{\refname}{\vspace{-2.5em}}

\endgroup
\end{document}